\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,array}
\usepackage{microtype}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,beginpenalty=10000}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2.2em,labelsep=.5em}
\setlist[itemize]{leftmargin=2.2em,labelsep=.6em}
\microtypesetup{factor=500}
\usepackage{needspace}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{9pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{9pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{9pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 2pt}}
\makeatletter
\def\thm@space@setup{\thm@preskip=9pt plus 2pt minus 1.5pt
 \thm@postskip=\thm@preskip}
\makeatother
\newenvironment{tablehere}[1][1.15]
 {\par\addvspace{10pt plus 2pt minus 1pt}\noindent\hfil
  \ignorespaces}
 {\par\addvspace{10pt plus 2pt minus 1pt}\noindent\ignorespacesafterend}

\hypersetup{
  pdftitle={Unique normal forms for the extensional lambda calculus with surjective pairing},
  pdfauthor={Maximiliano Onofre Mart\'inez}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\lpe}{\lambda\beta\eta\mathrm{SP}}
\newcommand{\pa}[2]{\langle #1,#2\rangle}
\newcommand{\cp}[3]{[#1,#2]_{#3}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dead}{\top}
\newcommand{\td}[1]{{#1}^{\circ}}
\newcommand{\ar}[1]{\mathrel{\mathmakebox[1.55em][l]{#1}}}
\newcommand{\red}{\mathrel{\to\mkern-15mu\to}}
\newcommand{\topi}{\to_{\pi}}
\newcommand{\topp}{\to_{p}}
\newcommand{\redc}{\mathrel{\red_{c}}}
\newcommand{\can}{\hookrightarrow}
\newcommand{\cans}{\mathrel{\hookrightarrow^{*}\mkern-1.5mu}}
\newcommand{\dup}{\succcurlyeq}
\newcommand{\dupo}{\succ}
\newcommand{\dups}{\succ_{\circ}}
\newcommand{\gen}{\cong}
\newcommand{\tod}{\to_{d}}
\newcommand{\redd}{\mathrel{\red_{d}}}
\newcommand{\jd}{\approx}
\newcommand{\dev}{\Rightarrow}
\newcommand{\sdev}{\mathrel{\Rightarrow^{+}\mkern-1.5mu}}
\newcommand{\toone}{\to_{1}}
\newcommand{\tos}{\to_{s}}
\newcommand{\toplus}{\to_{+}}
\newcommand{\redplus}{\mathrel{\red_{+}}}
\newcommand{\eqplus}{=_{+}}
\newcommand{\sub}[2]{[#1\mkern3mu{\coloneqq}\mkern3mu#2]}
\newcommand{\rul}[1]{\textup{(\textit{#1})}}
\newcommand{\rn}[1]{\text{\rul{#1}}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newenvironment{rules}[1][18em]
 {\[\setlength{\arraycolsep}{0pt}%
  \begin{array}{@{}w{l}{3.2em}w{r}{6.2em}w{l}{8.6em}w{l}{#1}@{}}}
 {\end{array}\]\ignorespacesafterend}

\title{Unique normal forms for the extensional\\ lambda calculus with surjective pairing}
\author{Maximiliano Onofre Mart\'inez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The untyped lambda calculus with $\beta$, $\eta$ and surjective pairing is not confluent. We prove that it nevertheless
has unique normal forms: two normal forms that are equal in the calculus are identical. Klop and de Vrijer proved this
without $\eta$ in 1989, and asked whether it also holds with $\eta$. The proof uses a calculus of de Vrijer, in which a term
may be replaced by two labelled copies of itself, and extends it to $\eta$. In this calculus equal terms have a common reduct,
and a normal form can only be duplicated. The theorem has been formalized in Lean~4, also for the calculus in which pairing and projections are constants.
\end{abstract}

\section{Introduction}

Terms are built from variables by abstraction $\lambda x.M$, application $MN$, pairs $\pa MN$ and projections $\pi_0M$ and
$\pi_1M$. They are taken up to renaming of bound variables, $\equiv$ is syntactic identity and $M\sub{x}{N}$ is substitution. The
reduction $\to$ of the calculus $\lpe$ is the closure under contexts of the rules
\begin{rules}[8em]
(\beta) & (\lambda x.M)N &{}\to M\sub{x}{N}, &\\
(\eta) & \lambda x.Mx &{}\to M & \text{if $x$ is not free in $M$,}\\
(\pi_0) & \pi_0\pa MN &{}\to M, &\\
(\pi_1) & \pi_1\pa MN &{}\to N, &\\
\rn{sp} & \pa{\pi_0M}{\pi_1M} &{}\to M. &
\end{rules}
We write $=$ for the equality generated by $\to$. A \emph{normal form} is a term without redexes.

Klop~\cite{Klop80} proved that surjective pairing destroys confluence, and this is also the case with $\eta$; see~\cite[Section~1.1]{Sto06}. So it is
not clear that a term has at most one normal form.

Klop and de Vrijer~\cite{KV89} proved that it does in the calculus without $\eta$, and asked whether this also holds with $\eta$
\cite[Section~5, question~(ii)]{KV89}. In their calculus, pairing and projections are constants. St\o vring \cite[Section~6]{Sto06} mentions the question
as open for $\lpe$, where $\pa MN$, $\pi_0M$ and $\pi_1M$ are term constructors. The two calculi do not have the same normal forms, so there are two questions. The
answer is yes to both. In this paper we give the proof for $\lpe$. Both results are formalized in Lean; see
Section~\ref{sec:lean}. We know of no earlier proof of either.

\begin{theorem}\label{thm:main}
If two normal forms of $\lpe$ are equal, they are identical.
\end{theorem}

The problem is rule \rul{sp}, which compares two copies of $M$: a reduction in one of them destroys the redex. Following
de Vrijer~\cite[Ch.~1]{dV87}, we use instead two rules that do not need identical copies, but only a second component that is equal to the
right one:
\begin{rules}[8em]
\rn{l} & \pa{\pi_0X}Y &{}\to X & \text{if $\pi_1X=Y$,}\\
\rn{r} & \pa Y{\pi_1X} &{}\to X & \text{if $\pi_0X=Y$.}
\end{rules}
Without restrictions they clash with the projections. If $\pi_1X=Y$, then $\pi_1\pa{\pi_0X}Y$ reduces to $\pi_1X$ by \rul{l} and to $Y$ by
$(\pi_1)$, and we only know that these are equal. So de Vrijer uses them in a calculus in which $\cp AB\gamma$ keeps two copies of one term, and in
which a position has a \emph{label}, usually a word over $\{0,1\}$. Where it begins with $0$, only the first component of a pair counts, and \rul{l} is
allowed; where it begins with $1$, only the second one counts, and \rul{r} is allowed. The two copies of a term are in labels that end with $0$ and with~$1$.

For instance, with $Q\equiv\pa{\pi_0X}{\pi_1X}$,
\[
Q\;\to\;\cp QQ\eps\;\to\;\cp XQ\eps\;\to\;\cp XX\eps\;\leftarrow\;X ,
\]
where $\eps$ is the empty word. Rule \rul{l} is used in copy $0$ and \rul{r} in copy $1$, and at the ends a term is duplicated. In this way
\rul{sp} is replaced by rules for which confluence can be proved, and any two equal terms have a common reduct $K$.

Now let $g$ and $h$ be equal normal forms. The point is that a normal form is almost inert in the calculus with copies: it can
only be duplicated, and its copies moved or cancelled. Take for example $g\equiv\pa{\pi_0x}y$. In copy $0$, rule \rul{l} would reduce it to $x$ if we had $\pi_1x=y$. But $\pi_1x$ and
$y$ are normal forms smaller than $g$. By induction on the size, if they were equal they would be identical, and they are not.
In general, if $\pa{\pi_0a}b$ is a part of a normal form and $\pi_1a=b$, then $\pi_1a\equiv b$ by induction, and there would be a redex of
\rul{sp}. So the common reduct $K$ of $g$ and $h$ consists of copies of $g$, and also of copies of $h$, and it follows that $g\equiv h$.

With $\eta$ there are two new difficulties. Duplication hides redexes of $\eta$: if $x$ is duplicated in $\lambda x.Mx$, we get
$\lambda x.M\cp xx\eps$. And $\lambda x.Mx$ and $M$ have to give the same label to $M$, since otherwise a step in $M$ could be allowed before $(\eta)$ and not after it. This is not so in de Vrijer's calculus. We
therefore label the body of an abstraction and the function part of an application as the whole term, let copies move out of these
two positions, and state $\eta$ for terms in which $x$ may have been duplicated.

Section~\ref{sec:calc} defines the calculus with copies and states what we need from it, Theorem~\ref{thm:common}: equal terms have a common
reduct. Section~\ref{sec:frozen} proves Theorem~\ref{thm:main} from it. The induction on the size is that of Klop and de Vrijer~\cite[Theorems~4.5 and~4.6]{KV89}. They apply it to terms without copies, using de Vrijer's
translation of reductions back to such terms~\cite[Ch.~1, \S4]{dV87}; here no translation is needed.
Sections~\ref{sec:tidy}--\ref{sec:common} prove Theorem~\ref{thm:common}. For de Vrijer's calculus, which has no $\eta$, the corresponding result is
\cite[Ch.~1, Theorems 2.5.4 and~3.4.3]{dV87}. We follow the plan of his proof: contraction and duplication are studied separately, and they are combined
through terms in which copies do not block any redex.

\section{The calculus with copies}\label{sec:calc}

Except for the labels of the body of an abstraction and of the function part of an application, and for the rules \rul{app}, \rul{abs} and
$(\eta)$, this calculus is that of de Vrijer~\cite[Ch.~1, \S2]{dV87}.

\subsection*{Pre-terms}
Pre-terms are built like terms, with one more construction: \emph{copies} $\cp AB\gamma$, where the \emph{index} $\gamma$ is a finite word over
$\{0,1\}$. The word \emph{pair} always means a pre-term $\pa PQ$, never $\cp AB\gamma$.

The two copies are versions of one term, so they have to be equal. To say this, let $\varphi$ erase second copies:
$\varphi(\cp AB\gamma)\equiv\varphi(A)$, and $\varphi$ commutes with the other constructions. For pre-terms, $A=B$ means
$\varphi(A)=\varphi(B)$. Since $\varphi$ commutes with substitution, $=$ is still a congruence, closed under substitution. A pre-term is
\emph{coherent} if $A=B$ for each $\cp AB\gamma$ in it. \emph{All pre-terms are assumed to be coherent.} All the relations defined below preserve
coherence and are contained in $=$; this will be used without mention.

\subsection*{Labels}
A \emph{label} is a finite word over $\{0,1\}$ or the symbol $\dead$. The word tells which projections are waiting around a position, the nearest
one first, and then in which copy we are. Copy $i$ is treated as if $\pi_i$ were waiting around it. The symbol $\dead$ marks the parts that do
not count: a position is \emph{dead} if its label is $\dead$, and \emph{live} otherwise.

We say ``$A$ in $\delta$'' for the pre-term $A$ considered at a position with label $\delta$; if no label is mentioned, it is $\eps$. We write
$\gamma\le\delta$ if $\gamma$ is a prefix of $\delta$; moreover $\gamma\le\dead$ for every $\gamma$. To \emph{raise} a label is to replace it by a
larger or equal one.

If a node has label $\delta$, its parts have the labels in the following table. Below $\dead$ every label is $\dead$.
\begin{tablehere}
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Node with label $\delta$ & Labels of its parts\\
\midrule
$\lambda x.A$ & $A$ has $\delta$\\
$FR$ & $F$ has $\delta$, $R$ has $\eps$\\
$\pi_iA$ & $A$ has $i\delta$\\
$\pa PQ$, with $\delta\equiv\eps$ & $P$ and $Q$ have $\eps$\\
$\pa PQ$, with $\delta\equiv0\gamma$ & $P$ has $\gamma$, $Q$ has $\dead$\\
$\pa PQ$, with $\delta\equiv1\gamma$ & $P$ has $\dead$, $Q$ has $\gamma$\\
$\cp AB\gamma$ & $A$ has $\gamma0$, $B$ has $\gamma1$\\
\bottomrule
\end{tabular}
\end{tablehere}
For example, in $\pi_0\pa ab$ with label $\eps$, the pair has label $0$, $a$ has label $\eps$ and $b$ is dead. By inspection of the table, if the
label of a node is raised, the labels of its parts are raised or do not change.

\subsection*{Equivalence up to dead positions}
We write $A\sim B$ in $\delta$ if $A$ and $B$ coincide except at dead positions, where they are only required to be equal in the sense of $=$. For
example, if $I\equiv\lambda z.z$, then $\pa a{Ib}\sim\pa ab$ in $0$. In $\dead$, $\sim$ is $=$. This is an equivalence relation. It is
preserved when the label is raised, by contexts and by substitution, and it preserves the shape of everything that is live.

\subsection*{The rules}
The rules act at live positions, and there are three kinds. \emph{Contraction} $\topi$ has the rules of the calculus, except $(\eta)$, and with \rul{l} and \rul{r} in
the place of \rul{sp}. \emph{Duplication} $\topp$ has one rule. \emph{Tidying} $\can$ cancels copies that are no longer needed, moves copies out
of the function part of an application and out of the body of an abstraction, and includes rule $(\eta)$. These steps can be made in any order, as we show in Section~\ref{sec:tidy}. In the table, $\delta$ is the label of the position.
In rule $(\eta)$, a \emph{tree of $x$} is $x$ or $\cp{X_0}{X_1}\gamma$, where $X_0$ and $X_1$ are trees of $x$. The rule allows $F'\not\equiv F$ because $x$ may occur in dead positions of $F$, where it does not count.
\begin{tablehere}
\begin{tabular}{@{}w{l}{3.2em}@{}w{r}{6.2em}@{}w{l}{8.6em}@{}w{l}{15em}@{}}
\toprule
Rule & \multicolumn{2}{@{}l@{}}{\hspace{.6em}Step} & Condition\\
\midrule
$(\beta)$ & $(\lambda x.A)R$&${}\ar\topi  A\sub{x}{R}$ &\\
$(\pi_i)$ & $\pi_i\pa{P_0}{P_1}$&${}\ar\topi  P_i$ &\\
\rul{l} & $\pa{\pi_0X}Y$&${}\ar\topi  X$ & $\pi_1X=Y$, and $\delta$ begins with $0$\\
\rul{r} & $\pa Y{\pi_1X}$&${}\ar\topi  X$ & $\pi_0X=Y$, and $\delta$ begins with $1$\\
\addlinespace
\rul{p} & $A$&${}\ar\topp \cp AA\delta$ & $A$ is not of the form $\cp XY\gamma$\\
\addlinespace
\rul{can} & $\cp{A_0}{A_1}\gamma$&${}\ar\can  A_i$ & $\gamma i\le\delta$\\
\rul{app} & $\cp AB\gamma R$&${}\ar\can \cp{AR}{BR}\gamma$ &\\
\rul{abs} & $\lambda x.\cp AB\gamma$&${}\ar\can \cp{\lambda x.A}{\lambda x.B}\gamma$ &\\
$(\eta)$ & $\lambda x.FX$&${}\ar\can  F'$ & $F\sim F'$ in $\delta$, $x$ is not free in $F'$,\\
 & & & and $X$ is a tree of $x$\\
\bottomrule
\end{tabular}
\end{tablehere}

We write $A\redc B$ if $B$ is obtained from $A$ by zero or more steps $\topi$, $\topp$, $\can$ and $\sim$. This is what we need from the calculus with
copies:

\begin{theorem}\label{thm:common}
If $M$ and $N$ are equal terms, there is a pre-term $K$ with $M\redc K$ and $N\redc K$ in $\eps$.
\end{theorem}

We first show how Theorem~\ref{thm:main} follows from this theorem, in Section~\ref{sec:frozen}. The proof of Theorem~\ref{thm:common} is longer,
and takes up Sections~\ref{sec:tidy}--\ref{sec:common}.

\section{Normal forms can only be duplicated}\label{sec:frozen}

In this section we prove Theorem~\ref{thm:main}. A \emph{normal form} is always a term, without copies, that is normal for the rules of the introduction.
The \emph{size} of a term is its number of nodes. Let $H(k)$ be the statement
\[
\text{equal normal forms of size at most $k$ are identical.}
\]
We prove $H(k)$ by induction on $k$. There are no terms of size $0$, so $H(0)$ holds.

\begin{definition}
Let $g$ be a term. A pre-term $t$ is \emph{made of copies of} $g$ if $\varphi(t)\equiv g$ and $\varphi(A)\equiv\varphi(B)$ for every
$\cp AB\gamma$ in $t$.
\end{definition}

Then $\varphi$ takes each part of $t$, also those inside second copies, to a part of $g$. The next lemma is the point where the normality of $g$ is used.

\begin{lemma}\label{lem:inert}
Assume $H(k)$. Let $g$ be a normal form of size at most $k+1$, and let $t$ be made of copies of $g$. Then $t$ has no redex of $\topi$ and no redex of
$(\eta)$.
\end{lemma}
\begin{proof}
A redex of $(\beta)$ or $(\pi_i)$ in $t$ would give one in $g$.

For \rul{l}, suppose that $\pa{\pi_0X}Y$ is a part of $t$ and $\pi_1X=Y$. Let $a\equiv\varphi(X)$ and $b\equiv\varphi(Y)$. Then
$\pa{\pi_0a}b$ is a part of $g$ and $\pi_1a=b$. Since $\pi_0a$ is normal, $a$ is normal and is not a pair, so $\pi_1a$ is normal. Its size is that of
$\pi_0a$. So $\pi_1a$ and $b$ have size at most $k$, and by $H(k)$ they are identical. Hence $g$ has a redex of \rul{sp}, which is impossible.
Rule \rul{r} is symmetric.

For $(\eta)$, suppose that $\lambda x.FX$ is a part of $t$, that $X$ is a tree of $x$ and that $F\sim F'$ with $x$ not free in $F'$. Let $a\equiv\varphi(F)$.
Since $\varphi(X)\equiv x$, the term $\lambda x.ax$ is a part of $g$, and $a$ is normal, of size at most $k$. Let $y$ be a new variable. As
$a=\varphi(F')$ and $x$ is not free in $\varphi(F')$, we have $a\sub{x}{y}=\varphi(F')=a$. Both $a\sub{x}{y}$ and $a$ are normal and have size at most $k$, so they are identical by $H(k)$. Hence $x$ is not free in $a$, and $g$ has a redex of
$(\eta)$, which is impossible.
\end{proof}

\begin{lemma}\label{lem:frozen}
Assume $H(k)$. Let $g$ be a normal form of size at most $k+1$. If $g\redc K$ in $\eps$, then $K\sim t$ for some $t$ made of copies of $g$.
\end{lemma}
\begin{proof}
Induction on the number of steps. We start with $g\sim g$. Let $K\sim t$, where $t$ is made of copies of $g$, and consider a step from $K$ to $K'$. If it is $\sim$, there is
nothing to do. Otherwise it is made at a live position, and there $t$ has the same shape as $K$. The conditions of the rules also hold in $t$: those of
\rul{l}, \rul{r} and $(\eta)$ are stated with $=$ and $\sim$, and the trees of $x$ in $(\eta)$ are live, so they do not change. So the same rule applies
in $t$, at the same position. By Lemma~\ref{lem:inert} it is \rul{p}, \rul{can}, \rul{app} or \rul{abs}. Let $t'$ be the result of applying it to $t$. Then $K'\sim t'$, and
$t'$ is again made of copies of $g$, by inspection of these four rules.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume $H(k)$, and let $g$ and $h$ be equal normal forms of size at most $k+1$. By Theorem~\ref{thm:common} and Lemma~\ref{lem:frozen} there are $t$, made of
copies of $g$, and $u$, made of copies of $h$, with $t\sim u$ in $\eps$.

We show that $g$ and $h$ have the same root, and that their immediate parts are equal. If $t$ and $u$ are not of the form $\cp AB\gamma$, they
have the same root, because $\sim$ preserves the shape of what is live, and their parts are related by $\sim$, so they are equal. The function $\varphi$ takes
these roots and parts to those of $g$ and $h$. If $t\equiv\cp AB\gamma$, then $u\equiv\cp{A'}{B'}\gamma$ with $A\sim A'$ in $\gamma0$, which is a
live position. Now $A$ is made of copies of $g$ and $A'$ of copies of $h$, and we repeat the argument with them.

If $g$ and $h$ are variables, they are the same. Otherwise their immediate parts are equal normal forms of size at most $k$, which are identical by $H(k)$.
So $g\equiv h$, and $H(k+1)$ is proved.
\end{proof}

\section{Tidying has a unique result}\label{sec:tidy}

The rest of the paper proves Theorem~\ref{thm:common}. We first show that the order in which copies are moved and cancelled does not matter. A pre-term is \emph{tidy}
in $\delta$ if no step $\can$ is possible in it. (We do not say ``normal'', because this has nothing to do with normal forms.)

\begin{lemma}\label{lem:term}
Tidying terminates.
\end{lemma}
\begin{proof}
Define the weight $w$ of a pre-term in a label. In $\dead$ it is $2$, and at live positions
\[
\begin{aligned}
w(x)&=2, &\qquad w(FR)&=w(F)\,w(R),\\
w(\lambda x.A)&=2\,w(A), &\qquad w(\pa PQ)&=w(P)\,w(Q),\\
w(\pi_iA)&=2\,w(A), &\qquad w(\cp AB\gamma)&=w(A)+w(B)+1.
\end{aligned}
\]
It is at least $2$, and at live positions it is strictly increasing in each live part. It does not increase when the label is raised, and $\sim$ does not change it. Every step decreases it.
For \rul{can} this is clear. For \rul{app}, \rul{abs} and $(\eta)$, with $a=w(A)$, $b=w(B)$ and $r=w(R)$:
\[
\begin{aligned}[b]
(a+b+1)\,r&>ar+br+1,\\
2\,(a+b+1)&>2a+2b+1,\\
2\,w(F)\,w(X)&>w(F)=w(F').
\end{aligned}\qedhere
\]
\end{proof}

In $M\cans N$ we also allow steps $\sim$; they do not change the weight. We often use induction on the weight. Note that a live part of a live node weighs less than the node.

\begin{lemma}\label{lem:tidybasic}
Let $M\can M_1$ in $\delta$.
\begin{enumerate}
\item In any $\delta'\ge\delta$, this is a step $\can$ or an instance of $\sim$.
\item $M\sub{x}{R}\can M'$ for some $M'\sim M_1\sub{x}{R}$, or $M\sub{x}{R}\sim M_1\sub{x}{R}$.
\item If $M\sim N$ in $\delta$, then $N\can N_1$ for some $N_1\sim M_1$. So $\sim$ preserves tidiness.
\item If $M\sim M\sub{x}{y}$ for a variable $y$, then $M_1\sim M_1\sub{x}{y}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Copies, abstractions and trees keep their shape when the label is raised and under substitution, and $\sim$ is preserved. If the position dies, the two sides are equal. This gives
(1) and (2). For (3), $\sim$ preserves what is live, and in $(\eta)$ the tree of $x$ is live, because the argument is in $\eps$. For (4), only $(\eta)$ is not
immediate; there $F'\sim F\sim F\sub{x}{y}\sim F'\sub{x}{y}$.
\end{proof}

In (4), $M\sim M\sub{x}{y}$ says that $x$ occurs in $M$ only at dead positions, where it does not matter. If $x$ is not free in $M$, the same is true of its reducts, up to~$\sim$:
$M_1\sub{x}{y}$ does not contain $x$ if $y\not\equiv x$.

\begin{lemma}\label{lem:tidyconf}
If $M\cans M_1$ and $M\cans M_2$ in $\delta$, there are $N_1\sim N_2$ with $M_1\cans N_1$ and $M_2\cans N_2$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:term} and~\ref{lem:tidybasic}(3) it suffices to join two single steps. Two steps at disjoint positions, or one inside a part that the other one keeps, are done one after the other, with
Lemma~\ref{lem:tidybasic}(1); in \rul{app}, a step in $R$ is done in both copies. The remaining cases are the following.
\begin{itemize}
\item \emph{\rul{can} at $\cp AB\gamma$, and \rul{app} or \rul{abs} moving the same copies.} After moving them, use \rul{can}. Two steps \rul{can} at the same node choose the same copy, since $\gamma0$ and
$\gamma1$ are not both prefixes of $\delta$.
\item \emph{$(\eta)$ at $\lambda x.FX$, and \rul{app} at $FX$.} Then $F\equiv\cp AB\gamma$ and $F'\equiv\cp{A'}{B'}\gamma$. The second result is $\lambda x.\cp{AX}{BX}\gamma$, and \rul{abs} and
two steps $(\eta)$ lead to $F'$.
\item \emph{$(\eta)$ at $\lambda x.FX$, and a step in $F$.} By Lemma~\ref{lem:tidybasic}(3) and~(4), $F'$ makes the same step, and the result can be chosen without $x$.
\item \emph{$(\eta)$ at $\lambda x.FX$, and a step in $X$.} A step in a tree of $x$ gives a tree of $x$.
\item \emph{Two steps $(\eta)$ at the same node.} Their results are related by $\sim$.\qedhere
\end{itemize}
\end{proof}

So every $M$ has in $\delta$ a \emph{tidied form} $\td M$, which is tidy, and unique up to $\sim$. If $M\cans N$ in $\delta$, then $\td M\sim\td N$. When necessary we say in which label it is taken.

\begin{definition}
A pre-term is \emph{legal} in $\delta$ if every live $\cp AB\gamma$ in it has a label $\ge\gamma$. It is \emph{good} if it is tidy and legal in $\eps$.
\end{definition}

A term is legal in every label. If a legal pre-term is tidy, then every live $\cp AB\gamma$ in it has label exactly $\gamma$, because \rul{can} does not apply.

\begin{lemma}\label{lem:legal}
Legality is preserved by all the rules, by $\sim$, and when the label is raised.
\end{lemma}
\begin{proof}
In no rule does a part that survives get a smaller label, except the copies in \rul{app} and \rul{abs}, and these have the same label as the node to which they move. In $(\beta)$ the argument goes from $\eps$ to a larger label. In \rul{l},
performed in $0\gamma$, $\pi_0X$ is in $\gamma$ and $X$ in $0\gamma$, which is the label of the result.
\end{proof}

\section{Duplication}\label{sec:dup}

We show that duplication is compatible with tidying, Theorem~\ref{thm:duptidy}, and confluent, Theorem~\ref{thm:dupconf}. Tidying may multiply a part, so that one duplication becomes several. We therefore use a relation, similar to one of de Vrijer~\cite[Ch.~1, 3.2.1]{dV87}, that makes many duplications at the same time, and does not see
tidying.

\begin{definition}\label{def:dup}
In a label $\delta$, the relation $M\dup K$ means that $M\cans M'$, $K\cans K'$ and $M'\dupo K'$ for some $M'$ and $K'$. The relation $M\dupo K$ holds in the following
cases.
\begin{enumerate}
\item $\delta$ is $\dead$ and $M=K$.
\item $\delta$ is a word and $M\dups K$. This means that $M$ and $K$ are the same variable, or have the same root and related parts, each in its label:
\[
\begin{aligned}
\lambda x.A&\dups\lambda x.A' &&\quad\text{if $A\dups A'$,}\\
FR&\dups F'R' &&\quad\text{if $F\dups F'$ and $R\dup R'$,}\\
\pi_iA&\dups\pi_iA' &&\quad\text{if $A\dup A'$,}\\
\pa PQ&\dups\pa{P'}{Q'} &&\quad\text{if $P\dup P'$ and $Q\dup Q'$,}\\
\cp AB\gamma&\dups\cp{A'}{B'}\gamma &&\quad\text{if $A\dup A'$ and $B\dup B'$.}
\end{aligned}
\]
\item \emph{Duplication}: $\delta$ is a word, $K\equiv\cp{K_0}{K_1}\delta$, and $M\dup K_i$ in $\delta i$ for $i=0,1$.
\end{enumerate}
\end{definition}

So $M\dup K$ says that, up to tidying, $K$ is $M$ with some parts duplicated. In (3), $M$ is duplicated, and then each copy may proceed independently. In $\lambda x.A$ and $FR$ this clause is not used directly for $A$ and $F$, because copies there would
move to the root. The \emph{size} of a derivation is its number of clauses; tidying does not count, so $M\dup K$ has the size of $M'\dupo K'$.

The relations $\dupo$ and $\dup$ are reflexive. They absorb $\sim$ on both sides, without changing the size of the derivation. If $K\cans K'$ and $M\dup K'$, then $M\dup K$.

\begin{lemma}[Parts]\label{lem:parts}
If the parts of two nodes of the same kind are related by $\dup$, each in its label, then the nodes are related by $\dup$.
\end{lemma}
\begin{proof}
In $\dead$ this holds because $=$ is a congruence. In a word, for $\pi_iA$, $\pa PQ$ and $\cp AB\gamma$ it is clause~(2). For the other two we use induction on the size. Let $A\dup A'$ in $\delta$. After tidying we may assume $A\dupo A'$. If $A\dups A'$, use
clause~(2). If $A'\equiv\cp{A_0}{A_1}\delta$ by clause~(3), then $\lambda x.A'\can\cp{\lambda x.A_0}{\lambda x.A_1}\delta$, and $\lambda x.A\dup\lambda x.A_i$ in $\delta i$ by the induction hypothesis, so
clause~(3) applies. For $FR$ the argument is the same, with \rul{app}.
\end{proof}

\begin{lemma}[Raising the label]\label{lem:raise}
Let $\delta\le\delta'$.
\begin{enumerate}
\item If $M\dup K$ in $\delta$, then $M\dup K$ in $\delta'$.
\item If $M\dupo K$ in $\delta$ and $M$ is tidy in $\delta'$, then $K\cans K'$ and $M\dupo K'$ in $\delta'$ for some $K'$, with a derivation that is not larger. If $M\dups K$ in $\delta$ and $\delta'$
is a word, we can choose $M\dups K'$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\delta'$ is $\dead$, use $=$. Otherwise both are proved by induction on the size.

(1) Tidying steps are raised by Lemma~\ref{lem:tidybasic}(1). In clause~(2) use the induction hypothesis and Lemma~\ref{lem:parts}. In clause~(3) let $\delta'\not\equiv\delta$, and let $\delta i\le\delta'$. Then
$K\can K_i$ in $\delta'$, and $M\dup K_i$ is raised from $\delta i$ to $\delta'$.

(2) We first consider a part $A$ of $M$, with $A\cans B\dupo B'$ and $A'\cans B'$ in its old label. Since $A$ is tidy in its new label, there the steps from $A$ to $B$ are instances of $\sim$. So $A\sim B$, the induction hypothesis
gives $B\dupo A''$ with $B'\cans A''$, and $A\dupo A''$. This settles the parts related by~$\dup$. For the body of an abstraction and the function part of an application, use the second statement of~(2). In
clause~(3), if $\delta i\le\delta'$, then $K\can K_i$, and the argument for a part applies to $M\dup K_i$.
\end{proof}

\begin{lemma}[Substitution]\label{lem:subst}
If $M\dup K$ in $\delta$ and $R\dup S$ in $\eps$, then $M\sub{x}{R}\dup K\sub{x}{S}$ in $\delta$.
\end{lemma}
\begin{proof}
Induction on the size, with Lemmas~\ref{lem:tidybasic}(2), \ref{lem:parts} and~\ref{lem:raise}(1). At an occurrence of $x$, $R\dup S$ is raised from $\eps$.
\end{proof}

\begin{lemma}[Trees]\label{lem:trees}
Let $X$ be a tree of $x$.
\begin{enumerate}
\item If $X$ is legal in $\delta$, then $x\dup X$ in $\delta$.
\item If $X\dup X'$ in a word $\delta$, then $X'\cans X''$ for some tree $X''$ of $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) In $\dead$ use $\varphi(X)\equiv x$. Otherwise let $X\equiv\cp{X_0}{X_1}\gamma$. If $\gamma\equiv\delta$, use induction and clause~(3). If not, $X$ cancels to one of the $X_i$, which is legal in $\delta$. (2) Induction on the size. Tidying takes trees
to trees, and in clause~(3) both copies reduce to trees.
\end{proof}

\begin{lemma}\label{lem:duplegal}
If $M$ is legal in $\delta$ and $M\dup K$ in $\delta$, then $\td K$ is legal.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:legal} it suffices that $K$ has a legal reduct if $M\dupo K$. Use induction on the size; in clause~(3) the index is the label.
\end{proof}

We now compare duplication with tidying. The only difficulty is $(\eta)$, whose condition says that a variable does not occur. The next lemma takes care of it.

\begin{lemma}\label{lem:idle}
Let $x$ and $y$ be different variables. If $M\dup K$ and $M\sim M\sub{x}{y}$ in $\delta$, there is $K'$ with $K\cans K'$, $M\dup K'$ and $K'\sim K'\sub{x}{y}$.
\end{lemma}
\begin{proof}
Induction on the size. By Lemma~\ref{lem:tidybasic}(4) we may assume $M\dupo K$. In $\dead$ take $K'\equiv K$: from $K=M$ and $M=M\sub{x}{y}$ we get $K=K\sub{x}{y}$. In the other clauses use the induction hypothesis for the
premises, and Lemma~\ref{lem:parts} to put the parts together.
\end{proof}

\begin{theorem}\label{thm:duptidy}
If $M\dup K$ and $M\cans M_1$ in $\delta$, then $M_1\dup K$ in $\delta$.
\end{theorem}
\begin{proof}
Induction on the weight of $M$ and, for the same weight, on the size. We may assume $M\dupo K$, with a derivation of the same size. Indeed, if $M\cans M'\dupo K'$ and $K\cans K'$, then $M'$ and $M_1$ have a common reduct $N$ up to $\sim$, by
Lemma~\ref{lem:tidyconf}. From $N\dup K'$ we get $M_1\dup K$. In $\dead$ there is nothing to prove.

\smallskip
\emph{Clause~\textup{(3)}.} Here $M\dup K_i$ in $\delta i$, with a smaller derivation. The steps from $M$ to $M_1$ are raised to $\delta i$, so $M_1\dup K_i$ by the induction hypothesis, and
$M_1\dupo\cp{K_0}{K_1}\delta$.

\smallskip
\emph{Clause~\textup{(2)}.} It suffices to consider one step $M\can M_1$, since $M_1$ weighs less than $M$, and then the induction hypothesis applies to the remaining steps. If the step is in a part, use the
induction hypothesis for the part, and Lemma~\ref{lem:parts}. There remain the steps at the root.

\smallskip
\emph{Rule \rul{can}}: $M\equiv\cp{A_0}{A_1}\gamma\can A_i$. Then $K\equiv\cp{A'_0}{A'_1}\gamma\can A'_i$, and $A_i\dup A'_i$ is raised from $\gamma i$ to $\delta$.

\smallskip
\emph{Rule \rul{app}}: $M\equiv\cp AB\gamma R$. Then $K\equiv\cp{A'}{B'}\gamma R'\can\cp{A'R'}{B'R'}\gamma$, and Lemma~\ref{lem:parts} gives $\cp{AR}{BR}\gamma\dup\cp{A'R'}{B'R'}\gamma$. Rule \rul{abs} is similar.

\smallskip
\emph{Rule $(\eta)$}: $M\equiv\lambda x.FX\can F'$. Then $K\equiv\lambda x.GY$ with $F\dups G$ and $X\dup Y$. As $F'\sim F$, also $F'\dups G$. Let $y$ be a new variable. Since $x$ is not free in $F'$, Lemma~\ref{lem:idle}
gives $G\cans G'$ with $F'\dup G'$ and $G'\sim G'\sub{x}{y}$. By Lemma~\ref{lem:trees}(2), $Y\cans Y'$ for a tree $Y'$ of $x$. So
\[
K\;\cans\;\lambda x.G'Y'\;\can\;G'\sub{x}{y}
\]
by $(\eta)$, and $F'\dup G'\sub{x}{y}$.
\end{proof}

\begin{theorem}\label{thm:dupconf}
If $M\dup K_1$ and $M\dup K_2$ in $\delta$, there are $L_1$ and $L_2$ with $K_1\dup L_1$, $K_2\dup L_2$ and $\td{L_1}\sim\td{L_2}$ in $\delta$.
\end{theorem}
\begin{proof}
Induction on the weight of $M$ and, for the same weight, on the sum of the two sizes. By Theorem~\ref{thm:duptidy} we may replace $M$ by $\td M$; if $M$ is not tidy, the weight decreases. So let $M$ be tidy. Replacing $K_1$ and $K_2$ by reducts, we
may assume $M\dupo K_1$ and $M\dupo K_2$.

In $\dead$ take $L_1\equiv L_2\equiv K_1$. If both derivations end with clause~(2), use the induction hypothesis for the parts, and Lemma~\ref{lem:parts}. The nodes built from $L_1$-parts and from $L_2$-parts have the same tidied form, because their parts
have the same tidied forms.

Otherwise, say, $K_1\equiv\cp{A_0}{A_1}\delta$ by clause~(3). In $\delta i$ we have $M\dup A_i$, with a smaller derivation, and $M\dup K_2$ by Lemma~\ref{lem:raise}. If $M$ is tidy in $\delta i$, the derivation of the second one
is not larger than before, by Lemma~\ref{lem:raise}(2); if not, replacing $M$ by its tidied form decreases the weight. So the induction hypothesis gives $A_i\dup L_{1i}$ and $K_2\dup L_{2i}$ in $\delta i$, where $L_{1i}$ and $L_{2i}$ have
the same tidied form. Take $L_j\equiv\cp{L_{j0}}{L_{j1}}\delta$. Then $K_1\dup L_1$ by Lemma~\ref{lem:parts} and $K_2\dup L_2$ by clause~(3).
\end{proof}

\begin{definition}
For $M$ tidy in $\eps$, $M\tod N$ means that $M\dupo K$ and $N\sim\td K$ in $\eps$ for some $K$. The relation $\redd$ is zero or more steps $\tod$, up to $\sim$. We write $M\jd N$ if $M\redd P$ and $N\redd P$ for some $P$.
\end{definition}

Let $\gen$ be the equivalence relation generated by $\dup$ in each label. It contains $\can$ and $\sim$, and it is preserved by all constructions, by substitution and when the label is raised.

\begin{lemma}\label{lem:tod}
Let $M$ and $N$ be pre-terms, in $\eps$.
\begin{enumerate}
\item If $M\dup N$, then $\td M\tod\td N$.
\item If $M$ is good and $M\tod N$, then $N$ is good.
\item If $M\redd N_1$ and $M\redd N_2$, then $N_1\jd N_2$. So $\jd$ is transitive.
\item If $M\gen N$, then $\td M\jd\td N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By Theorem~\ref{thm:duptidy}, $\td M\dup N$. As $\td M$ is tidy, $\td M\dupo N'$ for some $N'$ with $N\cans N'$, up to $\sim$, and $N'$ has the tidied form $\td N$. (2) is Lemma~\ref{lem:duplegal}. (3) It suffices to join two single steps
$M\tod\td{K_1}$ and $M\tod\td{K_2}$. Take $L_1$ and $L_2$ from Theorem~\ref{thm:dupconf}. By~(1), $\td{K_j}\tod\td{L_j}$, and $\td{L_1}\sim\td{L_2}$. (4) follows from (1) and~(3).
\end{proof}

\section{Developments}\label{sec:dev}

We now turn to contraction. As in the proof of Tait and Martin-L\"of for the lambda calculus, we contract several redexes of a pre-term at the same time.

\begin{definition}\label{def:dev}
A \emph{development} $M\dev D$ in $\delta$ is given by the following clauses, where in (2)--(5) the label $\delta$ is a word.
\begin{enumerate}
\item In $\dead$: $M\dev D$ if $M=D$. For a variable: $x\dev x$.
\item \emph{Congruences}: for $\lambda x.A$, $FR$, $\pi_iA$, $\pa PQ$ and $\cp AB\gamma$, with each part in its label.
\item $(\beta)$: if $A\dev A'$ in $\delta$ and $R\dev R'$ in $\eps$, then $(\lambda x.A)R\dev A'\sub{x}{R'}$.
\item $(\pi_i)$: if $P_i\dev P'$ in $\delta$, then $\pi_i\pa{P_0}{P_1}\dev P'$.
\item \rul{l}: if $\delta$ begins with $0$, $\pi_1X=Y$ and $X\dev X'$ in $\delta$, then $\pa{\pi_0X}Y\dev X'$. Similarly \rul{r}, if $\delta$ begins with $1$.
\end{enumerate}
\end{definition}

Duplication may hide a redex. For example, $\pi_0\pa PQ$ is a redex, but $\pi_0\cp{\pa PQ}{\pa PQ}0$, in label $\eps$, is not. The contraction can still be made in each copy, if the copies are first moved to the root. The next
definition does the two things at once.

\begin{definition}\label{def:split}
A \emph{split development} $M\sdev D$ is defined by the same clauses, with $\sdev$ in the place of $\dev$, and three more, in which $i=0,1$:
\[
\begin{aligned}
\pi_j\cp{P_0}{P_1}{j\gamma}&\sdev\cp{D_0}{D_1}\gamma &&\quad\text{if $\pi_jP_i\sdev D_i$ in $\gamma i$,}\\
\pa{\cp{P_0}{P_1}\gamma}Y&\sdev\cp{D_0}{D_1}{0\gamma} &&\quad\text{if $\pa{P_i}Y\sdev D_i$ in $0\gamma i$, and $\delta$ begins with $0$,}\\
\pa Y{\cp{P_0}{P_1}\gamma}&\sdev\cp{D_0}{D_1}{1\gamma} &&\quad\text{if $\pa Y{P_i}\sdev D_i$ in $1\gamma i$, and $\delta$ begins with $1$.}
\end{aligned}
\]
In the premises the root has to be contracted, by $(\pi_j)$ in the first clause, by \rul{l} in the second and by \rul{r} in the third, or again by the same new clause. We call $\pi_j$, \rul{l} or \rul{r} the \emph{type} of such a
contraction at the root.
\end{definition}

Note that an application can only be contracted by $(\beta)$.

\begin{lemma}\label{lem:devbasic}
The following holds for $\dev$ and for $\sdev$.
\begin{enumerate}
\item A development in $\delta$ is also one in any $\delta'\ge\delta$, and it has the same type if $\delta'$ is a word.
\item If $M\dev D$ in $\delta$ and $R\dev S$ in $\eps$, then $M\sub{x}{R}\dev D\sub{x}{S}$ in $\delta$, with the same type.
\item If $M\dev D$ and $M$ is legal in $\delta$, then $D$ is legal in $\delta$.
\item If $M\sim N$ and $M\dev D$, then $N\dev E$ for some $E\sim D$, with the same type. All free variables of $E$ occur in $N$.
\end{enumerate}
\end{lemma}
\begin{proof}
Induction on the development. In the clauses of Definition~\ref{def:split}, the labels of the premises do not depend on $\delta$. The conditions of \rul{l} and \rul{r} are equalities, so they are preserved by substitution and by $\sim$. In (4), a dead part
of $N$ is developed to itself.
\end{proof}

\begin{lemma}\label{lem:devconf}
If $M\dev D_1$ and $M\dev D_2$ in $\delta$, there is $E$ with $D_1\dev E$ and $D_2\dev E$ in $\delta$.
\end{lemma}
\begin{proof}
Induction on $M$. In $\dead$ take $E\equiv D_1$. If both contract the root by the same rule, or none of them does, use the induction hypothesis for the parts, and Lemma~\ref{lem:devbasic}. The rules \rul{l} and \rul{r} never compete, as they need different labels. There
remains the case where only the first one contracts the root.
\begin{itemize}
\item $(\beta)$, $M\equiv(\lambda x.A)R$. The second gives $(\lambda x.A_2)R_2$. Join the parts, and contract.
\item $(\pi_0)$, $M\equiv\pi_0\pa PQ$, with $P\dev D_1$ in $\delta$. If the second gives $\pi_0\pa{P_2}{Q_2}$, join $D_1$ and $P_2$, and contract. The only other possibility is that $\pa PQ$, which is in $0\delta$, is contracted by \rul{l}. Then
$P\equiv\pi_0X$ and $D_2\equiv\pi_0X_2$ with $X\dev X_2$ in $0\delta$. So $P\dev D_2$ in $\delta$, and we use the induction hypothesis for $P$. The case $(\pi_1)$ is symmetric, with \rul{r}.
\item \rul{l}, $M\equiv\pa{\pi_0X}Y$, with $X\dev D_1$ in $\delta$. If the second gives $\pa{\pi_0X_2}{Y_2}$, join $D_1$ and $X_2$; the condition still holds, and we contract. The only other possibility is that $X\equiv\pa PQ$ and $\pi_0X$ is contracted
by $(\pi_0)$. Then $D_2\equiv\pa{P_2}{Y_2}$, with $Y_2=Y=\pi_1X=Q$. Since $Q$ is dead in $X$, we have $X\dev D_2$, and we use the induction hypothesis for $X$. The case \rul{r} is symmetric.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}\label{lem:devtidystep}
Let $M$ be legal in $\delta$, $M\sdev D$ and $M\can M_1$. Then $M_1\cans M_2\sdev D_2$ for some $M_2$ and $D_2$ with $D_2\gen D$. If the development of $M$ has a type, that of $M_2$ has the same type, and if the first is a development $\dev$, so is the
second.
\end{lemma}
\begin{proof}
Induction on the development. No step $\can$ has a root of the form $\pi_iA$ or $\pa PQ$, so these nodes are still there after the step, and with them the type. If the step is in a part that is developed, use the induction hypothesis. This includes the premises of the new clauses:
for example, $\pi_jP_i$ becomes some $\pi_jP_i'$ with a development of the same type, so the clause applies again. The remaining cases are the following.

\smallskip
\emph{\rul{can}, \rul{app} or \rul{abs} at a node that is not contracted.} The same step is possible in~$D$.

\smallskip
\emph{\rul{abs} in a redex $(\lambda x.\cp AB\gamma)R$.} We continue with \rul{app}, and develop
\[
\cp{(\lambda x.A)R}{(\lambda x.B)R}\gamma\;\sdev\;\cp{A'\sub{x}{R'}}{B'\sub{x}{R'}}\gamma\;\equiv\;D .
\]

\smallskip
\emph{\rul{can} at the copies of a new clause}, for example $\pi_j\cp{P_0}{P_1}{j\gamma}\can\pi_jP_i$. Then $\gamma i\le\delta$, and $D\equiv\cp{D_0}{D_1}\gamma\can D_i$. The development $\pi_jP_i\sdev D_i$ is raised from
$\gamma i$ to $\delta$.

\smallskip
\emph{$(\eta)$ at a node $\lambda x.FX\can F'$ that is not the function of a contracted $(\beta)$.} The tree $X$ is developed to itself. If $FX$ is not contracted, then $D\equiv\lambda x.GX$ with $F\sdev G$. By
Lemma~\ref{lem:devbasic}(4), $F'\sdev G'$ for some $G'\sim G$ without $x$, and $D\can G'$. If $FX$ is contracted, this is by $(\beta)$. So $F\equiv\lambda z.P$, $F'\equiv\lambda z.P'$ with $P'\sim P$, and
\[
D\equiv\lambda x.E\sub{z}{X},\qquad P\sdev E .
\]
By Lemma~\ref{lem:devbasic}(4), $P'\sdev E'$ for some $E'\sim E$ without $x$. Take $D_2\equiv\lambda z.E'$, that is, $\lambda x.E'\sub{z}{x}$. By Lemma~\ref{lem:trees}(1), $x\dup X$ in $\eps$, so $D_2\dup D$ by Lemmas~\ref{lem:subst} and~\ref{lem:parts}.

\smallskip
\emph{$(\eta)$ at the function of a contracted redex $(\lambda x.FX)R$.} Take $M_2\equiv F'R$. Let $R\sdev S$, and let $X_S\equiv X\sub{x}{S}$. By Lemmas~\ref{lem:trees}(1) and~\ref{lem:subst}, $S\dup X_S$ in $\eps$. If $FX$ is not contracted, then $D\equiv G\sub{x}{S}\,X_S$
with $F\sdev G$, and $F'\sdev G'$ for some $G'\sim G$ without $x$. So $G'\sim G\sub{x}{S}$, and $D_2\equiv G'S\dup D$ by Lemma~\ref{lem:parts}. If $FX$ is contracted, then with $P$, $P'$, $E$ and $E'$ as before,
\[
D\equiv E\sub{x}{S}\sub{z}{X_S},\qquad D_2\equiv E'\sub{z}{S},\qquad E'\sim E\sub{x}{S},
\]
and $D_2\dup D$ by Lemma~\ref{lem:subst}.
\end{proof}

\begin{theorem}\label{thm:devtidy}
If $M$ is legal in $\delta$ and $M\sdev D$, then $\td M\sdev D'$ for some $D'\gen D$. If the first is a development $\dev$, so is the second.
\end{theorem}
\begin{proof}
Induction on the weight of $M$, with Lemma~\ref{lem:devtidystep}, and Lemma~\ref{lem:devbasic}(4) for $\sim$.
\end{proof}

\section{Developments and duplication}\label{sec:devdup}

\begin{theorem}\label{thm:devdup}
Let $M$ be legal in $\delta$, $M\sdev D$ and $M\dup K$ in $\delta$. Then $K\cans K'\sdev D'$ for some legal $K'$ and some $D'\gen D$.

Moreover, suppose that the root of $M$ is contracted, with type $\pi_j$, and that $M\equiv\pi_jW$ and $K\equiv\pi_jV$ with $W\dup V$ in $j\delta$. Then $K'$ can be chosen of the form $\pi_jV'$, with a development of the same type. The same holds
for type \rul{l}, if $M\equiv\pa WY$, $K\equiv\pa V{Y'}$, $W\dup V$ in the label of $W$ and $Y=Y'$; then $K'\equiv\pa{V'}{Y'}$. It also holds symmetrically for type \rul{r}.
\end{theorem}
\begin{proof}
We use induction on the weight of $M$ and, for the same weight, on the size of the derivation of $M\dup K$ or, in the second part, of $W\dup V$. By Lemma~\ref{lem:devtidystep} and Theorem~\ref{thm:duptidy} we may assume that $M$ is tidy, because a step
$\can$ decreases the weight and keeps the type. We may also assume $M\dupo K$ and, in the second part, $W\dupo V$. In $\dead$ take $K'\equiv D'\equiv K$.

\smallskip
\emph{Duplication of $M$}: $K\equiv\cp{K_0}{K_1}\delta$ and $M\dup K_i$ in $\delta i$. The development is raised to $\delta i$, and the induction hypothesis gives $K_i\cans K_i'\sdev D_i$ with $D_i\gen D$ in $\delta i$. So
\[
K\;\cans\;\cp{K_0'}{K_1'}\delta\;\sdev\;\cp{D_0}{D_1}\delta\;\gen\;\cp DD\delta\;\gen\;D ,
\]
where the last step is a duplication.

\smallskip
\emph{Congruences and $(\beta)$.} If $M\dups K$ and the root of $M$ is not contracted, use the induction hypothesis for the parts. If it is contracted by $(\beta)$, then $M\equiv(\lambda x.A)R$ and $K\equiv(\lambda x.A_1)R_1$. Use the induction hypothesis for
$A$ and $R$, contract, and use that $\gen$ is preserved by substitution.

\smallskip
\emph{Type $\pi_j$.} If $M\dups K$, we are in the situation of the second part, with a smaller derivation. So let $M\equiv\pi_jW$, $K\equiv\pi_jV$ and $W\dupo V$ in $j\delta$. There are three cases.

\smallskip
\emph{First}, $W$ is duplicated: $V\equiv\cp{V_0}{V_1}{j\delta}$ and $W\dup V_i$ in $j\delta i$. The induction hypothesis in $\delta i$ gives $\pi_jV_i\cans\pi_jV_i'\sdev D_i$ with $D_i\gen D$, of type $\pi_j$. Now a clause of
Definition~\ref{def:split} applies:
\[
K\;\cans\;\pi_j\cp{V_0'}{V_1'}{j\delta}\;\sdev\;\cp{D_0}{D_1}\delta\;\gen\;D .
\]

\smallskip
\emph{Second}, $W\dups V$ and $M$ is contracted by $(\pi_j)$. Then $W$ and $V$ are pairs. Use the induction hypothesis for their components $j$.

\smallskip
\emph{Third}, $W\dups V$ and $M$ is contracted by a clause of Definition~\ref{def:split}. Then $W\equiv\cp{P_0}{P_1}{j\gamma}$ and $V\equiv\cp{V_0}{V_1}{j\gamma}$. Use the induction hypothesis for $\pi_jP_0$ and $\pi_jP_1$, which weigh less.

\smallskip
\emph{Types \rul{l} and \rul{r}.} The proof is the same. For \rul{l}, let $\delta\equiv0\gamma$. If $W$ is duplicated, the index of $V$ is $\gamma$, and that of the result is $0\gamma$. If $M$ is contracted by rule \rul{l}, then $W\equiv\pi_0X$ and
$V\equiv\pi_0X_1$ with $X\dup X_1$ in $\delta$; use the induction hypothesis for $X$. The condition still holds, because $\pi_1X_1=\pi_1X=Y=Y'$.
\end{proof}

\section{Confluence}\label{sec:confl}

We show that a development, followed by a passage to a pre-term in which no redex is blocked by copies, has the diamond property.

\begin{definition}
For $M$ good, $M\toone N$ means that $M\dev D$ and $N\sim\td D$ in $\eps$ for some $D$.
\end{definition}

By Lemmas~\ref{lem:devbasic} and~\ref{lem:legal}, $N$ is then also good, and $\toone$ respects $\sim$.

\begin{lemma}\label{lem:oneconf}
Let $M$ be good.
\begin{enumerate}
\item If $M\toone N_1$ and $M\toone N_2$, there are $P_1\jd P_2$ with $N_1\toone P_1$ and $N_2\toone P_2$.
\item If $M\toone N$ and $M\redd P$, then $P\sdev D$ for some $D$ with $\td D\jd N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $M\dev D_j$ and $N_j\sim\td{D_j}$, and take $E$ from Lemma~\ref{lem:devconf}. Theorem~\ref{thm:devtidy}, applied to $D_j\dev E$, gives $N_j\dev E_j$ with $E_j\gen E$. Let $P_j\equiv\td{E_j}$. By Lemma~\ref{lem:tod}(4), $P_1\jd\td E\jd P_2$.

(2) Let first $M\sdev D_0$, and consider one step $M\tod P$, so that $M\dupo K$ and $P\sim\td K$. By Theorem~\ref{thm:devdup}, $K\cans K'\sdev D'$ with $K'$ legal and $D'\gen D_0$, and by Theorem~\ref{thm:devtidy}, $P\sdev D$ for some $D\gen D'$. Repeat this for each step from
$M$ to $P$. We start with $\td{D_0}\sim N$, and in the end $\td D\jd N$ by Lemma~\ref{lem:tod}(4).
\end{proof}

In (2) we may not get $P\toone Q$, because the development of $P$ may be split. As de Vrijer~\cite[Ch.~1, 3.2.5--3.2.7 and~3.4.1]{dV87}, we avoid this by going to pre-terms in which copies do not block any redex.

\begin{definition}
A live node is \emph{blocked} if it is of the form $\pi_i\cp AB\gamma$, or of the form $\pa{\cp AB\gamma}Y$ in a label that begins with $0$, or of the form $\pa Y{\cp AB\gamma}$ in a label that begins with $1$. A pre-term is \emph{simple} if it is good
and has no blocked node. We write $M\tos N$ if $M\redd N$ and $N$ is simple.
\end{definition}

\begin{lemma}\label{lem:simple}
Let $M$ and $N$ be good.
\begin{enumerate}
\item There is $P$ with $M\tos P$.
\item If $M\jd N$, there is $P$ with $M\tos P$ and $N\tos P$.
\item If $M\toone N$ and $M\tos P$, there is $Q$ with $P\toone Q$ and $N\jd Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Since $M$ is good, the index of the copies in a blocked node is their label. We move them to the root of the node:
\[
\begin{aligned}
\pi_i\cp AB{i\delta}&\;\text{ becomes }\;\cp{\pi_iA}{\pi_iB}\delta &&\quad\text{in $\delta$,}\\
\pa{\cp AB\gamma}Y&\;\text{ becomes }\;\cp{\pa AY}{\pa BY}{0\gamma} &&\quad\text{in $0\gamma$,}\\
\pa Y{\cp AB\gamma}&\;\text{ becomes }\;\cp{\pa YA}{\pa YB}{1\gamma} &&\quad\text{in $1\gamma$.}
\end{aligned}
\]
The old and the new pre-term are related by $\dup$: duplicate the node, and cancel in each copy. So after tidying we have a step $\tod$, by Lemma~\ref{lem:tod}(1). The weight of the whole pre-term decreases: that of the node goes from $2(w(A)+w(B)+1)$ to $2w(A)+2w(B)+1$, because the dead
component $Y$ has weight $2$. Tidying does not increase it. Repeat until no node is blocked.

(2) Apply (1) to a common reduct, which is good by Lemma~\ref{lem:tod}(2).

(3) By Lemma~\ref{lem:oneconf}(2), $P\sdev D$ with $\td D\jd N$. The new clauses of Definition~\ref{def:split} start from a blocked node, so they are not used: $P$ is simple, and the other clauses pass to parts with the same label. Hence $P\dev D$, and we take
$Q\equiv\td D$.
\end{proof}

\begin{definition}
For $M$ good, $M\toplus N$ means that $M\toone M'\tos N$ for some $M'$. The relation $\redplus$ is zero or more steps $\toplus$, and $\eqplus$ is the equivalence relation generated by $\toplus$ and $\sim$ between good pre-terms.
\end{definition}

\begin{theorem}\label{thm:confl}
If $M\eqplus N$, there is $P$ with $M\redplus P$ and $N\redplus P$, up to $\sim$.
\end{theorem}
\begin{proof}
Since $\toplus$ respects $\sim$, it suffices to prove the diamond property. Let $M\toone B_j\tos C_j$ for $j=1,2$. Lemma~\ref{lem:oneconf}(1) gives $B_j\toone E_j$ with $E_1\jd E_2$. By Lemma~\ref{lem:simple}(3) there are $Q_j$ with $C_j\toone Q_j$ and $E_j\jd Q_j$. Since $\jd$ is transitive,
$Q_1\jd Q_2$. By Lemma~\ref{lem:simple}(2) there is $P$ with
\[
C_1\toone Q_1\tos P\qquad\text{and}\qquad C_2\toone Q_2\tos P .
\]
Hence $C_1\toplus P$ and $C_2\toplus P$.
\end{proof}

\section{Equal terms have a common reduct}\label{sec:common}

\begin{lemma}\label{lem:connect}
If $M$ and $N$ are equal terms, then $\td M\eqplus\td N$.
\end{lemma}
\begin{proof}
We first note two facts about good pre-terms $A$ and $B$.
\begin{enumerate}
\item If $A\jd B$, then $A\eqplus B$. Indeed, by Lemma~\ref{lem:simple}(2) there is $P$ with $A\tos P$ and $B\tos P$. As $\toone$ is reflexive, $A\toplus P$ and $B\toplus P$.
\item If $A\toone A'$ and $A'\jd B$, then $A\eqplus B$, for the same reason.
\end{enumerate}
It suffices to consider one step $M\to N$, in the calculus of the introduction, of a redex in some context. Let $\delta$ be the label of its position. If $\delta$ is $\dead$, then $M\sim N$. If the redex is one of $(\eta)$, then $M\can N$, and $\td M\sim\td N$. If it is one of
$(\beta)$ or $(\pi_i)$, then $M\topi N$. In the case of \rul{sp}, let the redex be $S\equiv\pa{\pi_0X}{\pi_1X}$. If $\delta$ begins with $0$, then $M\topi N$ by \rul{l}, and if it begins with $1$, by \rul{r}. If $\delta$ is $\eps$, we duplicate first:
\[
S\;\topp\;\cp SS\eps\;\topi\;\cp XS\eps\;\topi\;\cp XX\eps
\qquad\text{and}\qquad
X\;\topp\;\cp XX\eps .
\]
So it remains to show that $\td A\eqplus\td B$ if $A\topi B$ or $A\topp B$, where $A$ is legal. If $A\topp B$, then $A\dup B$ by Lemma~\ref{lem:parts}. Hence $\td A\tod\td B$ by Lemma~\ref{lem:tod}(1), and (1) applies. If $A\topi B$, then $A\dev B$. By
Theorem~\ref{thm:devtidy}, $\td A\dev D$ with $D\gen B$. So $\td A\toone\td D$, and $\td D\jd\td B$ by Lemma~\ref{lem:tod}(4). Hence (2) applies.
\end{proof}

It remains to replace the big steps by the single steps of Section~\ref{sec:calc}.

\begin{lemma}\label{lem:single}
Let $M$ be legal in $\delta$.
\begin{enumerate}
\item If $M\dev D$ in $\delta$, then $M\redc D$ in $\delta$.
\item If $M\dup K$ in $\delta$, then $M\redc K'$ in $\delta$ for some $K'$ with $K\cans K'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Induction on the development. Develop first the parts, and then contract the root, if this is what the development does. The conditions of \rul{l} and \rul{r} are preserved, because they are equalities.

(2) Induction on the weight of $M$ and, for the same weight, on the size. In $\dead$, $M\sim K$. If $M$ is not tidy, then $M\redc\td M$, and $\td M\dup K$ by Theorem~\ref{thm:duptidy}; use the induction hypothesis. Let $M$ be tidy. Replacing $K$ by a reduct, we may assume $M\dupo K$. In
clause~(2) use the induction hypothesis for the parts, one after the other.

In clause~(3), $K\equiv\cp{K_0}{K_1}\delta$ and $M\dup K_i$ in $\delta i$. If $M$ is not of the form $\cp AB\gamma$, then $M\topp\cp MM\delta$, and the induction hypothesis gives $M\redc K_i'$ in
$\delta i$. If $M\equiv\cp{A_0}{A_1}\gamma$, then $\gamma\equiv\delta$, because $M$ is legal and tidy. In $\delta i$, $M\can A_i$, so $A_i\dup K_i$ by Theorem~\ref{thm:duptidy}. Since $A_i$ weighs less than $M$, the induction hypothesis gives $A_i\redc K_i'$.
In both cases $M\redc\cp{K_0'}{K_1'}\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:common}]
By Lemma~\ref{lem:connect} and Theorem~\ref{thm:confl} there is $P$ with $\td M\redplus P$ and $\td N\redplus P$, up to $\sim$. By Lemma~\ref{lem:single}, a step $\toone$ and a step $\tod$ between good pre-terms consist of steps of $\redc$, and so does $\toplus$. As
$M\redc\td M$, we get $M\redc P$, and in the same way $N\redc P$.
\end{proof}

\section{Formalization}\label{sec:lean}

Theorem~\ref{thm:main} is formalized in Lean~4 with Mathlib~\cite{Lean}. The formal proof follows the same plan as the one given here. It uses only the standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The calculus $\lpe$ is defined in the file \lean{SPEta/Statement.lean}. The result for the calculus with constants
is proved in an earlier commit of the same repository, \lean{b485b64}.

The main statements are the following, in the namespace \lean{SPEta}.
\begin{tablehere}[1.1]
\begin{tabular}{@{}l@{\qquad}l@{}}
\toprule
Statement & Lean declaration\\
\midrule
Lemma~\ref{lem:term} & \lean{LabSys.normStep_wellFounded}\\
Lemma~\ref{lem:tidyconf} & \lean{LabSys.normStep_confluent_modulo}\\
Theorem~\ref{thm:duptidy} & \lean{Simultaneous.Big.of_steps_left}\\
Theorem~\ref{thm:dupconf} & \lean{Simultaneous.Big.diamond}\\
Lemma~\ref{lem:devconf} & \lean{DevJoin.par_diamond}\\
Theorem~\ref{thm:devtidy} & \lean{RProjectionPlus.parSplit_normPath}\\
Theorem~\ref{thm:devdup} & \lean{Simultaneous.splitDev_big}\\
Theorem~\ref{thm:confl} (diamond property) & \lean{BigStep.bigStep_diamond}\\
Lemma~\ref{lem:connect} & \lean{Conversion.bigStepConv_start}\\
Theorem~\ref{thm:main} & \lean{un}\\
\bottomrule
\end{tabular}
\end{tablehere}

\section*{Use of AI}

The proof was developed, and the Lean code and this paper were written, by Claude (Anthropic), under the direction of the author.

\end{document}